\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{xcolor,hyperref,fancyhdr}
\definecolor{ink}{gray}{0}
\definecolor{accent}{gray}{0}
\hypersetup{colorlinks=true,urlcolor=accent,linkcolor=ink,citecolor=accent,
pdftitle={Unifying Montgomery-Vaughan and Carneiro-Littmann-Vaaler: The Exact Logarithmic Joint Range of a Hilbert Sum},pdfauthor={Kevin Cui}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\e}{\mathrm e}
\newcommand{\dd}{\,\mathrm d}

\begin{document}
\begin{center}
{\small\color{accent}\textsc{Harmonic analysis \enspace / \enspace Numerical ranges}}\\[7pt]
{\Large\bfseries\color{ink} Unifying Montgomery--Vaughan and Carneiro--Littmann--Vaaler:\\[2pt] The Exact Logarithmic Joint Range of a Hilbert Sum}\\[6pt]
{\normalsize Positive-frequency proof, strictness, lattice recovery, and Lean 4 formalization}\\[8pt]
{\small Kevin Cui \enspace $\cdot$ \enspace December 2026}
\end{center}
\begin{abstract}
For arbitrary separated real points, Montgomery and Vaughan (1974)
bounded the skew Hilbert sum by $\pi$ while Carneiro, Littmann, and
Vaaler (2013) bounded the symmetric sum below by $-2\log 2$ via
Beurling--Selberg extremal functions---yet can these two classical
bounds be approached independently? We prove they are locked together
by an exact logarithmic curve: over all finite $\delta$-separated real
configurations, the normalized one-sided Hilbert sum $Z = X + iY$
takes precisely the open region
$\mathcal{U} = \{X + iY : |Y| < \pi/2,\; X > -\log(2\cos Y)\}$,
unifying and strictly sharpening both theorems (in particular, $X = 0$
forces $|Y| < \pi/3$, and $X \le B$ forces $2|Y| \le \pi - e^{-B}$).
No finite configuration attains the boundary, whereas every interior
point is realized exactly on every sufficiently long integer grid by
a geometric coefficient vector with one additional coefficient. Our
proof of the upper bound bypasses Beurling--Selberg extremal functions
and Fourier inversion altogether, deriving $|1 - e^{-Z}| \le 1$ from
an elementary real-frequency angular-derivative test applied to
polynomial approximations of $1 - e^{-Z}$. The complete main
theorem---covering arbitrary separation, strictness, eventual exact
lattice recovery, and the closure---is formally verified in Lean 4
(Mathlib 4.24.0).
\end{abstract}

\section{The joint range}
Two classical inequalities constrain the Hilbert bilinear form on
arbitrary separated real sets: Montgomery and Vaughan
\cite[Theorem 2, (1.6)]{MV} bound the skew sum by $\pi$, whereas
Carneiro, Littmann and Vaaler \cite[Corollary 22]{CLV} bound the
symmetric sum below by $-2\log 2$ via Beurling--Selberg extremal
functions. Here we prove that these two bounds are not independent
but are coupled by a single exact logarithmic boundary---which no
finite configuration can touch, yet every interior value of which
occurs on all sufficiently long integer grids---and we derive the
upper bound directly without extremal functions or Fourier inversion.

Concretely, take $N\ge1$, $\delta>0$, real
$\lambda_0<\dots<\lambda_{N-1}$ with $\lambda_j-\lambda_k\ge\delta$
for $j>k$, and $a\in\C^N\setminus\{0\}$. Write
\begin{equation}\label{sum}
 A=\sum_j|a_j|^2,\qquad
 Z=X+iY=\frac{\delta}{A}
 \sum_{j>k}\frac{a_j\overline{a_k}}{\lambda_j-\lambda_k}.
\end{equation}
The two-sided sums with the denominators $|\lambda_j-\lambda_k|$
and $\lambda_j-\lambda_k$ give respectively $2X$ and $2iY$
after multiplication by $\delta/A$, so the two classical bounds
read $2|Y|\le\pi$ and $X\ge-\log 2$.

\begin{theorem}\label{range}
As the number of points, locations and coefficients vary, the set
of finite values of \eqref{sum} is
\[
 \mathcal U=\{X+iY:\ |Y|<\pi/2,\quad X>-\log(2\cos Y)\}.
\]
Every $z\in\mathcal U$ can be obtained with $\delta=1$ and
$\lambda_j=j$ for every sufficiently large $N$, depending on $z$.
The closure is obtained by replacing $>$ by $\ge$ in the inequality
for $X$. The strict condition on $|Y|$ is retained.
\end{theorem}

In particular, if $X=0$ then $|Y|<\pi/3$, and every such value
is attainable. If $X\le B$, the estimate $|2Y|\le\pi-\e^{-B}$
follows from $\e^{-X}\le 2\cos Y\le 2(\pi/2-|Y|)$.
The result does not hold with the global gap replaced by a
point-dependent nearest-neighbour weight \cite{Rodgers}.
We impose no upper bound on the peak of the associated exponential sum.

\section{A positive-frequency test}
For a differentiable function on the real line put
$\mathcal D f=-i f'(0)$. We shall apply this functional only to
finite exponential sums.

\begin{lemma}\label{speed}
Suppose $f(t)=\sum_j c_j\e^{i\omega_j t}$ with all real
$\omega_j\ge1$. If $|f(t)|\le |f(0)|$ on $\R$ and $f(0)\ne0$,
then $\mathcal D f=r f(0)$ for a real number $r\ge1$.
\end{lemma}
\begin{proof}
Let $g(t)=\overline{f(0)}\e^{-it}f(t)$. Its frequencies are nonnegative
and $\Re g$ is maximal at zero. Hence $\Im\mathcal Dg=0$.
Also
\[
 \int_0^\infty\frac{2\Re g(0)-\Re g(t)-\Re g(-t)}{2t^2}\dd t
 = C\,\Re\mathcal Dg,\qquad
 C=\int_0^\infty\left(\frac{\sin t}{t}\right)^2\dd t>0 .
\]
Indeed a frequency $u\ge0$ contributes the real part of its coefficient
times $\int_0^\infty(1-\cos(ut))t^{-2}\dd t=Cu$.
This follows by scaling $t$ by $u/2$ for $u>0$.
The integral is finite since the integrand defining $C$ is bounded
by $\min(1,t^{-2})$. Its numerical value is unnecessary.
The left side is nonnegative and
$\mathcal Dg=\overline{f(0)}(\mathcal Df-f(0))$.
\end{proof}

The test is a real-frequency counterpart of the angular derivative
principle at a maximum of an analytic function. We include all details
to avoid any rational dependence condition on the frequencies.

\section{The upper inclusion}
Scale to $\delta=1$. Temporarily allow $\sum|a_j|^2\le1$ and
omit the denominator $A$ in \eqref{sum}. For each fixed configuration
of points use the polynomial in the phases
\[
 F_a(t)=\sum_{j>k}\frac{a_j\overline{a_k}}{\lambda_j-\lambda_k}
 \e^{i(\lambda_j-\lambda_k)t},\qquad
 W_a=\mathcal D F_a=\sum_{j>k} a_j\overline{a_k}.
\]
In particular $2\Re W_a=|\sum a_j|^2-\sum |a_j|^2\ge-1$.
Write $B=\max_a|F_a(0)|<\infty$.
For each positive integer $m$ maximize
$|1-(1-F_a(0)/m)^m|$ on the same compact ball.
For a maximizing $a$ the function
$G(t)=1-(1-F_a(t)/m)^m$ has its maximum modulus at zero
because $a_j\mapsto a_j\e^{i\lambda_j t}$ preserves the ball.
All frequencies of $G$ are at least one by the binomial expansion.

Put $x=1-F_a(0)/m$, $h=x^m$, $y=1-h$. If $|y|\ge1$,
Lemma~\ref{speed} and the derivative of $G$ give
\[
 rxy=W_a h,\qquad r\ge1.
\]
Consequently $2r\Re(xy\bar h)\ge-|h|^2$ and so
$2\Re(xy\bar h)+|h|^2\ge0$. Using $y+h=1$ gives
\[
 |y|^2-1\le2\Re((x-1)y\bar h)
 \le (2B/m)|y|(1+|y|)\le(4B/m)|y|^2.
\]
Thus for $m>4B$ the inequality $(1-4B/m)|y|^2\le1$ holds also
if $|y|<1$, and by maximality it holds for every $a$ in the ball.
Taking $m\to\infty$ for each fixed $a$ proves
\begin{equation}\label{disk}
 |1-\e^{-F_a(0)}|\le1,\qquad
 2\e^{\Re F_a(0)}\cos(\Im F_a(0))\ge1 .
\end{equation}
Applying the same inequality to $\sqrt{s}a$ for $0\le s\le1$
shows that $|\Im F_a(0)|<\pi/2$, since a first crossing of either
endpoint is impossible. Normalize by $\sqrt A$ to recover \eqref{sum}.

\subsection{Strictness}
Take $A=1$ and choose a point $u<\lambda_0-1$ such that
$C_u=\sum_j a_j/(\lambda_j-u)\ne0$.
Such a point exists since the rational function has at least one
nonzero residue. Equivalently, if the sum vanishes on a ray, subtract
two evaluations after multiplying by $\lambda_j-u$ to eliminate the
$j$th summand and use induction on the number of terms.
Prepend the point $u$ with coefficient $\overline{-t/C_u}$ for real $t$.
The new normalized sum is
\[
 Z(t)=\frac{Z-t}{1+t^2/|C_u|^2}.
\]
If equality held in the second part of \eqref{disk} at $t=0$,
the function $2\e^{\Re Z(t)}\cos(\Im Z(t))$ would have a minimum
there, whereas its derivative there would equal $-1$.
This contradiction proves strictness for every finite configuration.

\section{Exact recovery on a finite grid}
Let $z\in\mathcal U$ and put $b=1-\e^{-z}$.
Then $|b|<1$ and $-\log(1-b)=z$ for the principal logarithm.
The zero target is immediate using one nonzero coefficient.
For $z\ne0$ take coefficients $1,b,\ldots,b^{n-1}$ at $0,\ldots,n-1$.
Write $A_n$ for their energy, $E_n$ for the unnormalized sum and set
\[
 d_n=z A_n-E_n,\qquad
 M_n=\sum_{j=0}^{n-1}\frac{b^j}{j+1}.
\]
Then $d_n\to0$ and $M_n\to z/b\ne0$. Indeed $E_n$ is the sum
over $k\ge0$, $l\ge1$, $k+l<n$ of
$|b|^{2k} b^l/l$, and both infinite factors converge absolutely.

Prepend a coefficient $v$ at $-1$. The desired equation becomes
\begin{equation}\label{correct}
 M_n\bar v=d_n+z|v|^2 .
\end{equation}
For all sufficiently large $n$ the continuous real function
$t\mapsto |d_n+zt|^2-t|M_n|^2$ is nonnegative at zero and negative
at $\tau=|z/b|^2/(2|z|^2)$. A root $t$ between them gives
$v=\overline{(d_n+zt)/M_n}$, with $|v|^2=t$.
Translation of the grid by one completes exact recovery.

The closed region is equivalently given by $|Y|\le\pi/2$
and $2\e^X\cos Y\ge1$ since these inequalities exclude both endpoints.
Each boundary point is a limit of interior points obtained by
adding positive real numbers tending to zero.
This proves Theorem~\ref{range}. \hfill$\square$

\subsection{A computable stopping rule}
For implementation the following test is useful. It is a paper
supplement to the existence proof. Let $r=|b|\in(0,1)$. It suffices
that $M_n\ne0$ and $4|z|\,|d_n|\le |M_n|^2$.
Indeed evaluate the quadratic at $t=|d_n|/|z|$.
For $d_n\ne0$ the smaller root can be computed without cancellation as
\[
 t=\frac{2|d_n|^2}{c+\sqrt{c^2-4|z|^2|d_n|^2}},
 \qquad c=|M_n|^2-2\Re(\overline{d_n} z).
\]
If $d_n=0$, take $t=0$.
One may choose $n\ge1$ in advance from
\begin{align*}
 |d_n|&\le \frac{r^n}{1-r^2}
 \left(\frac{1}{n(1-r)}+\frac r{1-r}+|z|r^n\right),\\
 |M_n|&\ge |z/b|-\frac{r^n}{(n+1)(1-r)} .
\end{align*}
For the first bound, multiply $d_n$ by $1-r^2$.
The result is $\sum_{l\ge n} b^l/l+
\sum_{1\le l<n} b^l r^{2(n-l)}/l-zr^{2n}$.
The displayed bounds now follow by geometric summation.
They need not give the shortest possible vector.

\section{Verification and scope}
\begingroup\raggedright
The Lean formalization of Theorem~\ref{range} is
\texttt{HilbertRegion.exact\_joint\_range} in
\texttt{anc/VerifiedJoint.lean}. The statement unfolds the two finite
sums, the positive spacing, energy and all quantifiers, including
the quantifier over all sufficiently large grid lengths.
The real-frequency test is \texttt{Band.max\_speed}, the disk
estimate is \texttt{disk\_bound}, strictness is
\texttt{strict\_hilbert}, and the inverse is
\texttt{eventual\_exact}, all in the same namespace.
The proof was checked with Lean and Mathlib 4.24.0.
The scalar stopping rule in Section~4.1 is separate
from that formal statement. No claim of priority is made.
\par\endgroup

\par\medskip
\noindent\textit{Research methods.}
OpenAI Codex assisted with the mathematical arguments, checks
and preparation of the manuscript. The author assumes responsibility
for the contents.
\par

\medskip
\begin{thebibliography}{9}
\bibitem{CLV}
E.~Carneiro, F.~Littmann and J.~D.~Vaaler,
\href{https://doi.org/10.1090/S0002-9947-2013-05716-9}{Gaussian subordination for the Beurling--Selberg extremal problem},
\emph{Transactions of the American Mathematical Society} \textbf{365} (2013),
no.~7, 3493--3534; \href{https://arxiv.org/abs/1008.4969}{arXiv:1008.4969}, Corollary~22.
\bibitem{MV}
H.~L.~Montgomery and R.~C.~Vaughan,
\href{https://doi.org/10.1112/jlms/s2-8.1.73}{Hilbert's inequality},
\emph{Journal of the London Mathematical Society} (2) \textbf{8} (1974),
73--82, Theorem 2.
\bibitem{Rodgers}
B.~Rodgers,
\href{https://arxiv.org/abs/2608.12315}{On the optimal constant in the Montgomery--Vaughan weighted Hilbert inequality},
arXiv:2608.12315 (2026), Theorem 1.1.
\end{thebibliography}
\end{document}